\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{navy}{HTML}{17385F}
\usepackage[colorlinks=true,allcolors=navy]{hyperref}
\hypersetup{pdftitle={Nonattainment of the Optimal Two-Chain Shellsort Coefficient},
  pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\I}{\mathcal I}
\newcommand{\abs}[1]{\lvert #1\rvert}
\title{Nonattainment of the Optimal Two-Chain\\ Shellsort Coefficient}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle

\begin{abstract}
Pang Wei expressed the optimal leading coefficient for Shellsort on a uniform
interleaving of two sorted chains as an infimum over finite blocks of odd gaps.
We prove that every such block admits a strict improvement. Repetition preserves
the coefficient and amplifies the difference between the endpoint cost and the
mean cost. Depending on the sign of this difference, removing or adding the
two outermost residues lowers the coefficient. We also give a four-gap block
with coefficient approximately \(0.47412879\) for natural logarithms.
\end{abstract}

\section{The finite-block problem}

Consider Shellsort \cite{shell} on \(n=2m\) distinct keys, uniformly distributed
over the permutations increasing separately in the even and odd positions.
A table of strictly decreasing positive gaps below \(n\), ending in \(1\), is
chosen before the input is drawn. Each pass insertion-sorts the positions in
each residue class modulo its gap. Let \(U_{2,m}\) be the minimum expected total
number of key comparisons, including stopping comparisons, starting from this
partially sorted input. The first gap can exceed two and there is no divisibility
condition on successive gaps.

Following Pang Wei \cite[\S7.1]{wei}, an \emph{odd block} consists of an odd
integer \(B\ge3\) and a list \(H=(h_1,\ldots,h_p)\) of odd integers with
\(B>h_1>\cdots>h_p=1\). For odd \(s\ge1\) put
\[
 \I_s=\{-(s-1)/2,\ldots,(s-1)/2\},
 \qquad \rem_s(d)\in\I_s,\quad \rem_s(d)\equiv d\pmod{s}.
\]
For any \(d\in\Z\), start at \(d_0=d\) and set
\[
 b_j=\left\lfloor\frac{d_{j-1}+(h_j-1)/2}{h_j}\right\rfloor,\qquad
 d_j=d_{j-1}-b_j h_j=\rem_{h_j}(d_{j-1})
 \quad (1\le j\le p).
\]
Write
\[
 f_H(d)=\frac12\sum_{j=1}^p\abs{b_j},\qquad
 \mu(B,H)=\frac1B\sum_{d\in\I_B}f_H(d),\qquad
 R(B,H)=\frac{p+\mu(B,H)}{2\log B}.
\]
All logarithms are natural. The factor \(1/2\) in \(f_H\) accounts for the two
keys involved in each shift \cite[proof of Theorem~7.3]{wei}.

Pang Wei's Theorem~7.5 \cite[pp.~16--18]{wei} gives
\begin{equation}\label{eq:gamma}
 \lim_{m\to\infty}\frac{U_{2,m}}{n\log m}
 =\gamma,\qquad \gamma=\inf_{(B,H)}R(B,H).
\end{equation}
The question immediately following that theorem asks whether some finite
block attains the infimum. The following result answers this in the negative.

\begin{theorem}\label{thm:main}
For every odd block \((B,H)\) there is an odd block \((B',G)\) such that
\(R(B',G)<R(B,H)\). In fact, for every sufficiently large integer \(k\) one
can choose \(B'\) from \(\{B^k-2,B^k+2\}\) with
\[
 G=(B^{k-1}H,B^{k-2}H,\ldots,BH,H).
\]
Here \(tH\) multiplies each entry of \(H\) by \(t\), and the lists are concatenated.
\end{theorem}

Only the interpretation of \(\gamma\) as a sorting cost uses the limit
in \eqref{eq:gamma}. The strict improvement is a finite statement.
It leaves open the exact value of \(\gamma\) and allows the choice of block
to vary with the input size.

\section{Two estimates for the cost}

\begin{lemma}\label{lem:end}
The function \(f_H\) is even and
\(\abs{f_H(d+1)-f_H(d)}=1/2\) for every integer \(d\).
\end{lemma}
\begin{proof}
Negating the initial value negates each quotient and residue. For adjacent
initial values, consider the first step with unequal quotients. Such a step
exists since both final residues are zero. The incoming values still differ
by one, so the quotients at that step are consecutive integers and the
residues are opposite endpoints of the centered interval. This includes
gap \(1\), when both residues are zero. By symmetry the remaining costs
agree. The absolute values of the two consecutive quotients differ by one.
\end{proof}

\begin{lemma}\label{lem:size}
Every odd block satisfies
\(\log B<\mu(B,H)+2p\). In particular \(R(B,H)>1/4\).
\end{lemma}
\begin{proof}
We use an exponential weight on integer displacements, as in the entropy
argument of \cite[Corollary~7.2]{wei}. The \(B\) vectors of quotients obtained
from \(\I_B\) are distinct since \(d=\sum_j b_jh_j\). By convexity,
\[
 B\exp(-\mu(B,H))\le \sum_{d\in\I_B}\exp(-f_H(d))
 \le\left(\sum_{u\in\Z}\exp(-\abs{u}/2)\right)^p
 =\left(1+\frac{2}{\sqrt e-1}\right)^p<e^{2p}.
\]
Indeed \(e>9/4\), so the base on the left of the last inequality is less
than \(5<e^2\). Take logarithms and use \(\mu(B,H)\ge0\).
\end{proof}

\section{Repetition and the two endpoint changes}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put \(L=B^k\) and form \(G\) as in the statement. Its entries decrease
strictly even at a boundary between lists, since \(h_1<B\). We first
evaluate its cost exactly. The centered scaling identity in the proof of
\cite[Theorem~7.5]{wei} gives, for odd \(t,h\ge1\), \(u\in\Z\) and \(v\in\I_t\),
\[
 \rem_{th}(tu+v)=t\rem_h(u)+v.
\]
The right side is congruent to \(tu+v\) modulo \(th\) and has absolute value
at most \(t(h-1)/2+(t-1)/2=(th-1)/2\). Thus the quotient at gap \(th\)
is exactly the quotient for \(u\) at gap \(h\).

We next compute the average cost and the endpoint cost of the repeated
block. Each \(d\in\I_L\) has a unique expansion \(d=\sum_{i=0}^{k-1}B^ia_i\) with
\(a_i\in\I_B\). Indeed, these sums lie in \(\I_L\), reduction modulo \(B\)
recovers the lowest digit, and there are \(L\) choices. At level \(i\) the
lower digits give an element of \(\I_{B^i}\). The scaling identity shows
that \(B^iH\) processes \(a_i\) with those lower digits unchanged. Each
list ends by reducing its digit to zero. Consequently
\[
 f_G(d)=\sum_{i=0}^{k-1} f_H(a_i).
\]
Set \(\mu=\mu(B,H)\) and \(F=f_H((B-1)/2)\). Averaging over digit vectors,
then using the all-maximal digit vector at the right endpoint, gives
\[
 \mu(L,G)=k\mu,\qquad f_G((L-1)/2)=kF.
\]
In particular \(R(L,G)=R(B,H)\). For the two changes below, compare
numerators against \(c\) times logarithms, where
\[
 c=2R(B,H)=\frac{p+\mu}{\log B}>\frac12,\qquad kp+k\mu=c\log L.
\]

\emph{Case \(F>\mu\).}
Change \(L\) to \(L-2\). This is legal for \(k\ge2\), since
\(L-B^{k-1}h_1\ge 2B^{k-1}>2\).
The two deleted terms each cost \(kF\). Hence
\[
 k p+\mu(L-2,G)=c\log L-\frac{2k(F-\mu)}{L-2}.
\]
For \(k(F-\mu)>c\) the subtracted quantity exceeds
\(c\log(L/(L-2))\), since \(\log(1+x)\le x\) for \(x\ge0\).
Thus the new numerator is strictly below \(c\log(L-2)\).

\emph{Case \(F\le\mu\).}
Change \(L\) to \(L+2\). By Lemma~\ref{lem:end} each new endpoint costs at
most \(kF+1/2\), giving
\[
 kp+\mu(L+2,G)
 \le c\log L+\frac{2k(F-\mu)+1}{L+2}
 \le c\log L+\frac{1}{L+2}.
\]
Since \(\log(1+2/L)\ge 2/(L+2)\) and \(c>1/2\), this is strictly below
\(c\log(L+2)\). This also covers exact equality of \(F\) and \(\mu\).
\end{proof}

\section{A four-gap upper bound}

Take \(B=3287\) and \(H=(503,59,7,1)\). For each gap, sum the absolute
quotients over starting values \(d=1,\ldots,1643\). The resulting totals are
\[
 2667,\quad 3355,\quad 3345,\quad 2725.
\]
These sums can be checked without enumerating all 1643 starting values.
The magnitudes of both the quotient and the remainder depend only on the
input magnitude. Record nonzero magnitudes with their multiplicities.
Write \([M]\) for one copy of each positive integer through \(M\), with
\([0]\) empty.
At gap \(h\), write \(M=qh+r\) with \(0\le r\le (h-1)/2\) in the cases below.
For \(u=(h-1)/2\), one copy of \([M]\) gives \(2q\) copies of \([u]\)
and one of \([r]\) as outgoing magnitudes. Its quotient sum is
\[
 hq(q-1)/2+q(u+1+r).
\]
Indeed the \(q\) full periods each contain two copies of every nonzero
magnitude. In period \(i\), starting at \(ih+1\), the quotients are \(i\)
on \(u\) entries and \(i+1\) on the other \(u+1\). The final \(r\) quotients
are \(q\). For example, \(1643=3\cdot503+134\), so the first
pass leaves six copies of \([251]\) and one copy of \([134]\).
The table records the inputs and totals for all four passes.
\[
\begin{array}{rlr}
\toprule
 h & \text{Incoming magnitudes with multiplicity} & \text{Absolute quotient sum}\\
\midrule
 503 & [1643] & 2667\\
 59 & 6[251]+[134] & 3355\\
 7 & 52[29]+6[15]+[16] & 3345\\
 1 & 444[3]+58[1]+[2] & 2725\\
\bottomrule
\end{array}
\]
Evenness cancels the factor \(1/2\) in \(f_H\) when summing over both
signs, so \(\mu(B,H)=12092/3287\). By Theorem~\ref{thm:main},
\[
 \gamma<\frac{25240}{6574\log 3287}
 <\frac{1094}{387\log387},
\]
improving the block from \cite[Corollary~7.4]{wei}. The middle quantity is
approximately \(0.47412879\). The second inequality follows by integer
arithmetic from \(387^{53}<3287^{39}\) and
\(53\cdot6574\cdot1094>39\cdot25240\cdot387\).

\begin{corollary}
If \(R(B_i,H_i)\to\gamma\), then \(B_i\to\infty\) and the number \(p_i\)
of gaps in \(H_i\) is \(\Theta(\log B_i)\).
\end{corollary}
\begin{proof}
Bounded radices allow only finitely many blocks, all strictly above
\(\gamma\). By Lemma~\ref{lem:size}, writing \(R_i=R(B_i,H_i)\),
\[
 (1-2R_i)\log B_i<p_i\le 2R_i\log B_i.
\]
The upper bound for \(\gamma\) is strictly below \(1/2\), as is seen for
example from \(3287>(11/4)^8>e^8\) and \(25240<8\cdot3287\).
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI models were used extensively to develop the arguments, draft the
manuscript, check the proofs and references, and verify the arithmetic.

\end{document}